\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\Cmb}{C_{\mathrm{mb}}}
\newcommand{\Csb}{C_{\mathrm{sb}}}
\newcommand{\RE}{\operatorname{Re}}
\newcommand{\IM}{\operatorname{Im}}
\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\us}{\_\allowbreak}

\title{A Kernel-Verified Uniform Bound of $0.85084$ for the \texorpdfstring{Krzy{\.z}}{Krzyz} Coefficient Problem}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $f(z) = \sum_{n \ge 0} a_n z^n$ be holomorphic in the unit disk with $0 < |f(z)| \le 1$.
Krzy{\.z} conjectured in 1968 that $|a_n| \le 2/e \approx 0.7358$ for every $n \ge 1$.
The conjecture is established in the published literature for $n \le 5$ and in recent computer-assisted preprints for $n = 6$ and $n = 7$, while the bounds valid for all $n$ simultaneously that are cited in the recent literature remain those of Horowitz (1978), $|a_n| \le 0.99988$, and Ermers (1990), $|a_n| \le 0.99918$.
We prove that $|a_n| \le \Cmb < 0.85084$ for every $n \ge 1$, where $\Cmb \approx 0.8508332193$ is an explicit closed-form constant; in particular $|a_8| < 0.85084$.
The margin $1 - \Cmb$ is $181.59$ times the margin of Ermers's bound, and the bound closes $56.45\%$ of the gap between the trivial bound $1$ and the conjectured value $2/e$.
The proof reduces, via the finite Carath{\'e}odory--Toeplitz theorem, to singular inner functions with at most $n$ atoms, whose $n$-th coefficient is an oscillatory integral $\frac{1}{2\pi} \int \cos(\varphi(\theta) - n\theta - \theta_0) \, d\theta$; the distribution of the phase derivative $\varphi'$ is controlled by a cotangent Cauchy--Schwarz inequality.
The new ingredients are a coupling of the sublevel and superlevel oscillation losses at the inner level crossings of $\varphi'$, which halves the boundary penalty of a direct estimate, and a ten-band Fubini decomposition of the superlevel set, which is combined by Abel summation into an explicit concave profile.
A single-cutoff version of the argument gives $|a_n| < 0.86587$.
All results are formalized in Lean~4 and checked by the Lean kernel using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; the single-cutoff bound is registered in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-03-000074}.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $\D = \{z \in \mathbb{C} : |z| < 1\}$, and let $\cB$ denote the class of holomorphic functions $f(z) = \sum_{n \ge 0} a_n z^n$ on $\D$ with $0 < |f(z)| \le 1$ for all $z \in \D$.
In 1968 Krzy{\.z}~\cite{krzyz1968} conjectured that
\begin{equation}
\label{eq:conjecture}
|a_n| \le \frac{2}{e} \approx 0.7357588823 \qquad (f \in \cB,\ n \ge 1),
\end{equation}
with equality for the rotations of $\exp(-(1 + z^n)/(1 - z^n))$.

\paragraph{Known cases.}
The cases $n = 1$ and $n = 2$ are classical, and the cases $n = 3$ (Hummel, Scheinberg, and Zalcman~\cite{hummel1977}), $n = 4$ (Tan~\cite{tan1983} and Brown~\cite{brown1987}), and $n = 5$ (Samaris~\cite{samaris2003}) were settled subsequently; see Mart{\'i}n, Sawyer, Uriarte-Tuero, and Vukoti{\'c}~\cite{martin2015} for a modern account of the problem.
Computer-assisted proofs have recently been announced for $n = 6$ by Wikstr{\"o}m~\cite{wikstrom2026} and for $n = 7$ by Xie~\cite{xie2026}; the second version of~\cite{wikstrom2026} verifies the case $n = 7$ independently.
Other approaches and related questions include Szapiel's approach~\cite{szapiel1994}, the analogous coefficient problem for nonvanishing $H^p$ functions studied by Brown~\cite{brown1985}, the connection with an entropy conjecture found by Agler and McCarthy~\cite{agler2021}, structural properties of extremal functions~\cite{macdonald2026a}, a convolution inequality~\cite{macdonald2026b}, related extremal problems~\cite{instanes2026}, and a local form of the conjecture~\cite{stupin2026}.

\paragraph{Uniform bounds.}
For bounds valid for all $n \ge 1$ simultaneously, Horowitz~\cite{horowitz1978} proved
\[
|a_n| \le 1 - \frac{1}{3\pi} + \frac{4}{\pi} \sin \frac{1}{12} \approx 0.9998772379,
\]
and Ermers~\cite{ermers1990} improved this to
\[
|a_n| \le \frac{4}{5} + \frac{4}{\pi} \sin \frac{\pi}{20} \approx 0.9991785470.
\]
Krushkal~\cite{krushkal2022,krushkal2023} has published claimed proofs of the full conjecture.
Wikstr{\"o}m~\cite{wikstrom2026} notes that these proofs are not generally accepted, and Instanes, Llinares, and Vukoti{\'c}~\cite{instanes2026} treat the conjecture as open and cite the bounds of Horowitz and Ermers as the standing uniform bounds.
Both of these bounds lie within $10^{-3}$ of the trivial bound $|a_n| \le 1$.

\subsection{Main results}

Let $\delta_1, \dots, \delta_{10}$ and $c_1, \dots, c_{10}$ be the positive rational numbers listed in Table~\ref{tab:schedule} (Section~\ref{sec:schedule}), and define
\begin{equation}
\label{eq:profile-intro}
F(x) = \frac{27}{47}\, x + \frac{4}{45\pi} + \frac{49}{45\pi} \sin(\pi x)
+ \sum_{k=1}^{10} \frac{2\delta_k}{\pi} \sin\Bigl(\frac{c_k \pi x}{2}\Bigr),
\qquad
x_0 = \frac{29753}{40000}.
\end{equation}
With $F'$ the derivative of $F$, set
\begin{equation}
\label{eq:Cmb}
\Cmb = F(x_0) + \max\Bigl\{ F'(x_0) \Bigl(\frac{1}{2} - x_0\Bigr),\ F'(x_0) (1 - x_0) \Bigr\}.
\end{equation}
Numerically, $\Cmb \approx 0.8508332193$.

\begin{theorem}[Uniform coupled multi-band bound]
\label{thm:main}
For every $f \in \cB$ and every $n \ge 1$,
\[
|a_n| \le \Cmb < \frac{85084}{100000} < \frac{851}{1000}.
\]
In particular, $|a_8| < 0.85084$.
\end{theorem}

In the Lean formalization, $F$ is \texttt{coupledMultiBandProfile krzyzMultiBandCutoffs} and $\Cmb$ is \texttt{krzyzMultiBandExact}.
The four assertions of Theorem~\ref{thm:main} are the theorems \texttt{krzyz\us uniform\us bound\us multiband\us exact} ($|a_n| \le \Cmb$), \texttt{krzyz\us uniform\us bound\us multiband\us lt} ($|a_n| < 85084/100000$), \texttt{krzyz\us uniform\us bound\us lt\us three\us digit} ($|a_n| < 851/1000$), and \texttt{krzyz\us eighth\us coefficient\us bound\us lt} ($|a_8| < 85084/100000$).
Each of them is stated for $f \colon \mathbb{C} \to \mathbb{C}$ that is complex differentiable, nonvanishing, and bounded by $1$ in modulus on the open unit ball, with $a_n$ written as \texttt{iteratedDeriv n f 0 / n!}; this is exactly the class $\cB$.

The argument also has a simpler single-cutoff version, which we present as a warm-up in Section~\ref{sec:warmup}.

\begin{theorem}[Uniform single-cutoff bound]
\label{thm:single}
For every $f \in \cB$ and every $n \ge 1$,
\[
|a_n| \le \Csb := \frac{10}{13} \Bigl(1 - \frac{\arccos(10/13)}{\pi}\Bigr) + \frac{\sqrt{69}}{13\pi} + \frac{18}{91\pi} < \frac{86587}{100000}.
\]
Moreover, $\Cmb < \Csb$.
Numerically, $\Csb \approx 0.8658611630$.
\end{theorem}

In Lean, these assertions are proved as \texttt{krzyz\us uniform\us bound\us exact} ($|a_n| \le \Csb$, where $\Csb$ is \texttt{krzyzBoundExact}), \texttt{krzyz\us uniform\us bound\us lt} ($|a_n| < 86587/100000$), and \texttt{krzyzMultiBandExact\us lt\us krzyzBoundExact} ($\Cmb < \Csb$).

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{Uniform bounds $|a_n| \le C$ valid for all $n \ge 1$. The column ``$\times$ Ermers'' is $(1 - C)/(1 - C_{\mathrm{E}})$, where $C_{\mathrm{E}} = \frac45 + \frac4\pi \sin\frac{\pi}{20}$ is Ermers's constant, and the last column is $(1 - C)/(1 - 2/e)$. All decimals are rounded floating-point evaluations of the closed forms.}
\label{tab:comparison}
\begin{tabular}{@{}lllll@{}}
\toprule
Bound & $C$ & $1 - C$ & $\times$ Ermers & Gap closed \\
\midrule
Horowitz (1978)~\cite{horowitz1978} & $0.9998772379$ & $0.0001227621$ & $0.1494$ & $0.0465\%$ \\
Ermers (1990)~\cite{ermers1990} & $0.9991785470$ & $0.0008214530$ & $1.0000$ & $0.3109\%$ \\
Single cutoff, $\Csb$ (Theorem~\ref{thm:single}) & $0.8658611630$ & $0.1341388370$ & $163.2946$ & $50.7638\%$ \\
Multi-band, $\Cmb$ (Theorem~\ref{thm:main}) & $0.8508332193$ & $0.1491667807$ & $181.5890$ & $56.4510\%$ \\
Conjectured value $2/e$ & $0.7357588823$ & $0.2642411177$ & $321.6753$ & $100\%$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:comparison} compares the constants.
Theorem~\ref{thm:main} does not settle the conjecture for any new index, since $\Cmb$ is still far from $2/e$.
For $n \le 7$ the sharp bound $2/e$ has been established in the literature or in the recent computer-assisted preprints recalled above.
The interest of Theorem~\ref{thm:main} is its uniformity in $n$: for every $n \ge 8$ it improves the margin $1 - C$ of the uniform bounds of Horowitz and Ermers by a factor of more than $180$.

\subsection*{Overview of the proof}

\paragraph{Reduction (Section~\ref{sec:reduction}).}
A function $f \in \cB$ either has $a_n = 0$ for all $n \ge 1$ or can be written $f = \zeta e^{-p}$ with $|\zeta| = 1$ and $\RE p > 0$.
For $0 < \rho < 1$, the finite Carath{\'e}odory--Toeplitz theorem applied to the Fourier coefficients of $\RE p(\rho e^{i\theta})$ produces a singular inner function $f_\mu = \exp(-\sum_j m_j \frac{e^{it_j} + z}{e^{it_j} - z})$ with at most $n$ atoms whose $n$-th coefficient dominates that of $e^{-p(\rho z)}$.
On the unit circle, $f_\mu(e^{i\theta}) = e^{i\varphi(\theta)}$ with $\varphi(\theta) = -\sum_j m_j \cot\frac{\theta - t_j}{2}$, so that $|\coef{n} f_\mu| = \frac{1}{2\pi} \int \cos(\varphi(\theta) - n\theta - \theta_0)\, d\theta$ for a suitable $\theta_0$.
It therefore suffices to bound this oscillatory integral uniformly over atomic configurations with at most $n$ atoms.

\paragraph{Slope geometry (Section~\ref{sec:slope}).}
The phase derivative $\varphi'(\theta) = \sum_j m_j / (2 \sin^2 \frac{\theta - t_j}{2})$ is strictly convex between consecutive atoms and blows up at the atoms.
A cotangent Cauchy--Schwarz inequality bounds $\int_{\{\varphi' \le \lambda\}} \varphi'$ by $\lambda \, |\{\varphi' > \lambda\}|$.
For the normalized cumulative slope distribution $I(t) = \frac{1}{2\pi} \int \min(t, \varphi'/n)$, this yields $I(\gamma) \ge \sqrt{\gamma}\, I(1)$ for $\gamma \ge 1$.

\paragraph{Oscillation losses (Section~\ref{sec:warmup}).}
Writing $g(\theta) = \varphi(\theta) - n\theta - \theta_0$, the coefficient equals $1 - L$, where $L = \frac{1}{2\pi} \int (1 - \cos g)$.
On the sublevel set $\{\varphi' < n\}$ the phase $g$ decreases with speed less than $n$, and on the superlevel set $\{\varphi' > n\}$ it increases.
Whenever $g$ moves monotonically through a total angle $\Delta$, the weighted loss $\int |g'| (1 - \cos g)$ is at least $H(\Delta) = \Delta - 2 \sin(\min(\pi/2, \Delta/2))$.
A direct estimate with a single slope cutoff $\gamma = 100/9$ gives Theorem~\ref{thm:single}.
In it, each monotone superlevel piece pays an additive penalty of up to $2M_0$, where $M_0 = \tau/n$ and $\tau = 1/(\gamma - 1) = 9/91$; this is $4M_0$ per atom interval.

\paragraph{Coupling and bands (Section~\ref{sec:coupled}).}
If the boundary terms of the superlevel estimate are kept, the penalty in each atom interval becomes $2M_0 + M_0 (\sin g(c_L) - \sin g(c_R))$, where $c_L < c_R$ are the two crossings of $\varphi' = n$ when $\min \varphi' < n$, and $c_L = c_R = \theta_s$ (the unique minimizer of $\varphi'$ in the interval) when $\min \varphi' \ge n$.
When $c_L < c_R$, the sublevel estimate on $(c_L, c_R)$ involves the same difference $\sin g(c_L) - \sin g(c_R)$, while when $c_L = c_R$ that difference vanishes.
Bounding this common difference once by $\psi(\Delta) = \Delta - H(\Delta)$, where $\Delta$ is the phase drop across $(c_L, c_R)$, absorbs it into the sublevel loss and halves the additive penalty to $2M_0$ per atom interval.
In addition, the superlevel weight is split into $K$ Fubini bands between the cutoffs $M_0 < M_1 < \dots < M_K$.
After Jensen's inequality, the band losses are bounded below by Abel summation along the comparison ray $u_k^* = x/(s_k + 1)$ singled out by $I(s^2) \ge s\, I(1)$.
The result is the explicit profile $F$ of~\eqref{eq:profile-intro}, evaluated at $\max\{1/2, I(1)\}$.

\paragraph{Certification (Section~\ref{sec:schedule}).}
The profile is concave on $[0, 1]$, so it lies below its tangent line at $x_0$.
The constant~\eqref{eq:Cmb} is bounded by exact rational arithmetic, using alternating Taylor polynomials of degrees $9$, $8$, and $6$ and the enclosure $3.141592 < \pi < 3.141593$.

\medskip
\noindent
The full proof of Theorems~\ref{thm:main} and~\ref{thm:single} is formalized in Lean~4~\cite{moura2021} with Mathlib, in $11$ files and $9{,}385$ lines.
Section~\ref{sec:verification} describes the formalization, its trust boundary, and an independent Python audit.
Throughout the paper, formally proved statements are linked to the corresponding Lean declarations, or, when an auxiliary step appears inside a larger proof, to the containing Lean theorem.

\section{Reduction to atomic singular inner functions}
\label{sec:reduction}

For a function $h$ holomorphic near $0$ we write $\coef{n} h = h^{(n)}(0)/n!$, so that $a_n = \coef{n} f$.

\begin{definition}[Atomic configurations]
\label{def:atomic}
An \emph{atomic configuration} $\mu$ consists of an integer $N \ge 1$, masses $m_0, \dots, m_{N-1} > 0$, and angles $t_0 < t_1 < \dots < t_{N-1} < t_0 + 2\pi$.
Its Herglotz transform, singular inner function, boundary phase, and boundary slope are
\begin{align*}
S_\mu(z) &= \sum_{j=0}^{N-1} m_j \, \frac{e^{it_j} + z}{e^{it_j} - z},
&
f_\mu(z) &= \exp(-S_\mu(z)),
\\
\varphi_\mu(\theta) &= -\sum_{j=0}^{N-1} m_j \cot\frac{\theta - t_j}{2},
&
\varphi_\mu'(\theta) &= \sum_{j=0}^{N-1} \frac{m_j}{2 \sin^2 \frac{\theta - t_j}{2}},
\end{align*}
where the last two are defined for $\theta \notin \bigcup_j (t_j + 2\pi\mathbb{Z})$.
In Lean these are \texttt{AtomicConfig}, \texttt{atomicHerglotz}, \texttt{atomicInner}, \texttt{atomicPhase}, and \texttt{atomicSlope}.
\end{definition}

Since $\RE S_\mu > 0$ on $\D$, we have $f_\mu \in \cB$.
For $|z| = 1$, $z = e^{i\theta}$, one computes $\frac{e^{it} + e^{i\theta}}{e^{it} - e^{i\theta}} = i \cot\frac{\theta - t}{2}$, so $f_\mu$ has unimodular boundary values $e^{i\varphi_\mu(\theta)}$ away from the atoms.
The function $\varphi_\mu$ is $2\pi$-periodic, and $\varphi_\mu'$ is its derivative.

\begin{lemma}[Logarithmic representation]
\label{lem:log}
Let $f \in \cB$.
Then either $f^{(n)}(0) = 0$ for all $n \ge 1$, or there exist $\zeta \in \mathbb{C}$ with $|\zeta| = 1$ and a holomorphic function $p$ on $\D$ with $\IM p(0) = 0$, $\RE p > 0$ on $\D$, and $f = \zeta e^{-p}$ on $\D$.
\end{lemma}

\noindent Lean: \texttt{exists\us holomorphic\us neg\us log}.

\begin{proof}
If $|f(z_0)| = 1$ for some $z_0 \in \D$, the maximum modulus principle forces $f$ to be constant, so all derivatives of positive order vanish.
Otherwise $0 < |f| < 1$ on $\D$.
Since $\D$ is simply connected and $f$ has no zeros, $f/\zeta$ with $\zeta = f(0)/|f(0)|$ has a holomorphic logarithm that is real at $0$.
Let $p$ be its negative.
Then $\IM p(0) = 0$, and $\RE p = -\log|f| > 0$.
\end{proof}

\begin{lemma}[Carath{\'e}odory--Toeplitz domination]
\label{lem:toeplitz}
Let $p$ be holomorphic on $\D$ with $\IM p(0) = 0$ and $\RE p > 0$.
Let $n \ge 1$, let $0 < \rho < 1$, and put $q(z) = p(\rho z)$.
Then either $\coef{n} e^{-q} = 0$, or there is an atomic configuration $\mu$ with $N \le n$ such that $|\coef{n} e^{-q}| \le |\coef{n} f_\mu|$.
\end{lemma}

\noindent Lean: \texttt{exists\us atomic\us dominating\us coeff}.

\begin{proof}
The function $q$ is holomorphic on a neighborhood of the closed disk, so $u(\theta) = \RE q(e^{i\theta})$ is continuous and positive.
Let $\hat u(k) = \frac{1}{2\pi} \int_0^{2\pi} u(\theta) e^{-ik\theta}\, d\theta$ (Lean: \texttt{circleFourier}).
Writing $q(z) = \sum_{k \ge 0} b_k z^k$, we have $u(\theta) = \RE b_0 + \frac12 \sum_{k \ge 1} (b_k e^{ik\theta} + \overline{b_k} e^{-ik\theta})$.
Since $b_0 = q(0)$ is real, this gives $b_0 = \hat u(0)$ and $b_k = 2\hat u(k)$ for $k \ge 1$.
The Toeplitz matrix $T = (\hat u(k - j))_{0 \le j, k \le n}$ is Hermitian and positive definite, because
\[
\xi^* T \xi = \frac{1}{2\pi} \int_0^{2\pi} u(\theta) \Bigl| \sum_{k=0}^n \xi_k e^{-ik\theta} \Bigr|^2 d\theta > 0
\qquad (\xi \ne 0)
\]
(Lean: \texttt{toeplitz\us hermitian\us and\us pos}).
Let $\lambda > 0$ be the smallest eigenvalue of $T$; then $T - \lambda I$ is Hermitian, positive semidefinite, and singular.
By the finite Carath{\'e}odory--Toeplitz theorem (in Lean, \texttt{caratheodory\us toeplitz\us representation} asserts the existence of such $\lambda > 0$ by selecting the minimal eigenvalue inside its proof), either $\hat u(k) = 0$ for $1 \le k \le n$, or there is an atomic configuration $\mu$ with $N \le n$ such that
\[
\hat u(0) - \lambda = \sum_{j} m_j,
\qquad
\hat u(k) = \sum_{j} m_j e^{-ikt_j} \quad (1 \le k \le n).
\]
In the first case, $q \equiv b_0 \pmod{z^{n+1}}$, hence $\coef{n} e^{-q} = 0$.
In the second case, the expansion $\frac{e^{it} + z}{e^{it} - z} = 1 + 2\sum_{k \ge 1} e^{-ikt} z^k$ gives $S_\mu \equiv q - \lambda \pmod{z^{n+1}}$.
The $n$-th coefficient of $e^{-h}$ depends only on the coefficients of $h$ of order at most $n$, so
\[
\coef{n} e^{-q} = e^{-\lambda} \coef{n} e^{-(q - \lambda)} = e^{-\lambda} \coef{n} f_\mu,
\]
and $e^{-\lambda} < 1$.
\end{proof}

\begin{lemma}[Boundary integral]
\label{lem:boundary}
For every atomic configuration $\mu$ and every $n \ge 0$ there is $\theta_0 \in \R$ such that
\[
|\coef{n} f_\mu| = \frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} \cos\bigl(\varphi_\mu(\theta) - n\theta - \theta_0\bigr)\, d\theta.
\]
\end{lemma}

\noindent Lean: \texttt{atomicInner\us coeff\us eq\us cos\us integral}.

\begin{proof}
For $0 < r < 1$, Cauchy's formula gives $\coef{n} f_\mu = \frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} f_\mu(re^{i\theta}) r^{-n} e^{-in\theta}\, d\theta$.
Take $r = r_k = 1 - 1/(k + 2) \ge 1/2$.
The integrands are bounded by $2^n$ because $|f_\mu| \le 1$ on $\D$.
For every $\theta$ that is not congruent to an atom, they converge to $e^{i(\varphi_\mu(\theta) - n\theta)}$ as $k \to \infty$.
By dominated convergence, $\coef{n} f_\mu = \frac{1}{2\pi} \int e^{i(\varphi_\mu(\theta) - n\theta)}\, d\theta$.
Choosing $\theta_0$ with $\coef{n} f_\mu = |\coef{n} f_\mu| e^{i\theta_0}$ and taking real parts after multiplication by $e^{-i\theta_0}$ gives the claim.
\end{proof}

\begin{proposition}[Reduction]
\label{prop:reduction}
Let $n \ge 1$ and $C \ge 0$.
Suppose that for every atomic configuration $\mu$ with $N \le n$ and every $\theta_0 \in \R$,
\[
\frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} \cos\bigl(\varphi_\mu(\theta) - n\theta - \theta_0\bigr)\, d\theta \le C.
\]
Then $|a_n| \le C$ for every $f \in \cB$.
\end{proposition}

\noindent Lean: \texttt{krzyz\us reduction\us to\us atomic\us cos\us integral}.

\begin{proof}
By Lemma~\ref{lem:log}, either $a_n = 0 \le C$, or $f = \zeta e^{-p}$ and $|a_n| = |\coef{n} e^{-p}|$.
In the second case, let $0 < \rho < 1$.
Then $\coef{n} e^{-p(\rho z)} = \rho^n \coef{n} e^{-p}$.
Lemmas~\ref{lem:toeplitz} and~\ref{lem:boundary} and the hypothesis give $\rho^n |a_n| \le C$; in the first alternative of Lemma~\ref{lem:toeplitz} the left side is $0 \le C$.
Letting $\rho \to 1$ gives $|a_n| \le C$.
\end{proof}

\begin{remark}
Reductions of the extremal problem to singular inner functions with at most $n$ atoms go back to Hummel, Scheinberg, and Zalcman~\cite{hummel1977}.
We have included a complete argument because it is part of the formalization.
The hypothesis $C \ge 0$ handles functions with $a_n = 0$.
\end{remark}

\section{Geometry of the boundary slope}
\label{sec:slope}

Fix an atomic configuration $\mu$ and write $\varphi = \varphi_\mu$.
Put $t_N = t_0 + 2\pi$.
The \emph{atom intervals} are $A_j = (t_j, t_{j+1})$ for $0 \le j < N$ (Lean: \texttt{atomOpen}, with endpoints \texttt{atomPoint}).
They are pairwise disjoint, and their union is $J = (t_0, t_0 + 2\pi)$ minus the finite set $\{t_1, \dots, t_{N-1}\}$.
On each $A_j$ the functions $\varphi$ and $\varphi'$ are smooth, and $\varphi'$ is the derivative of $\varphi$.

\begin{lemma}[Shape of the slope]
\label{lem:shape}
Let $0 \le j < N$ and $A_j = (a, b)$.
\begin{enumerate}
\item[(i)] The function $\varphi'$ is positive, continuous, and strictly convex on $(a, b)$, and $\varphi'(\theta) \to +\infty$ as $\theta \to a^+$ and as $\theta \to b^-$.
Hence $\varphi'$ has a unique minimizer $\theta_s \in (a, b)$, is strictly decreasing on $(a, \theta_s]$, and is strictly increasing on $[\theta_s, b)$.
\item[(ii)] For every $\lambda \in \R$ there are $a < c_L \le \theta_s \le c_R < b$ with
\[
\{\theta \in (a, b) : \varphi'(\theta) < \lambda\} = (c_L, c_R),
\qquad
\varphi' > \lambda \text{ on } (a, c_L) \cup (c_R, b).
\]
If $c_L < c_R$, then $\varphi'(c_L) = \varphi'(c_R) = \lambda$.
If $c_L = c_R$, then $c_L = c_R = \theta_s$ and $\lambda \le \varphi'(\theta_s)$.
\item[(iii)] For every $\lambda \in \R$ the level set $\{\theta \in J : \varphi'(\theta) = \lambda\}$ is finite, and in particular Lebesgue-null.
\end{enumerate}
\end{lemma}

{\raggedright\noindent Lean declarations: \texttt{strictConvexOn\us atomicSlope\us atomOpen}, \texttt{tendsto\us atomicSlope\us left}, \texttt{tendsto\us atomicSlope\us right}, \texttt{exists\us unique\us min\us atomOpen}, \texttt{exists\us levelCrossings\us atomOpen}, \texttt{setOf\us atomicSlope\us eq\us finite}, and \texttt{volume\us atomicSlope\us eq\us zero}.\par}

\begin{proof}
For $m > 0$, the function $h(v) = m/(2 \sin^2(v/2))$ satisfies $h''(v) = m(2 + \cos v)/(4 \sin^4(v/2)) > 0$ on $(0, 2\pi)$.
On $A_j$ every summand of $\varphi'$ is a translate of such a function restricted to an interval on which $\sin\frac{\theta - t_i}{2} \ne 0$, so $\varphi'$ is strictly convex there.
The summands for the atoms at $a$ and at $b$ (the latter is the atom $t_0$ when $j = N - 1$, by periodicity) tend to $+\infty$ at the respective endpoints.
Parts (ii) and (iii) follow from (i) and the intermediate value theorem; a strictly convex function takes each value at most twice.
\end{proof}

The following inequality is the analytic core of the slope estimates.

\begin{lemma}[Cotangent Cauchy--Schwarz inequality]
\label{lem:cotcs}
For every $\lambda > 0$,
\[
\int_{\{\theta \in J : \varphi'(\theta) \le \lambda\}} \varphi'(\theta)\, d\theta
\le \lambda \, \bigl|\{\theta \in J : \varphi'(\theta) > \lambda\}\bigr|.
\]
\end{lemma}

\noindent Lean: \texttt{cotangent\us cauchy\us schwarz} (with the private lemmas \texttt{cot\us outer\us integral\us eq} and \texttt{block\us cotangent\us cs}).

\begin{proof}
Let $E = \{\varphi' \le \lambda\}$ and $U = \{\varphi' > \lambda\}$, both taken within $J$.
If $E$ is null there is nothing to prove.
Otherwise, since $E$ has positive measure while $\{\varphi' = \lambda\}$ is finite by Lemma~\ref{lem:shape}(iii), there exists a base point $\theta_b \in J$ with $\varphi'(\theta_b) < \lambda$.
By Lemma~\ref{lem:shape}(ii), the set $U$ together with the atoms forms, on the circle $\R / 2\pi\mathbb{Z}$, a finite disjoint union of open arcs that avoid $\theta_b$; each arc contains at least one atom and has endpoints satisfying $\varphi' = \lambda$.
Relabeling the atoms cyclically starting after $\theta_b$ (Lean: \texttt{AtomicConfig.\allowbreak shiftAfter}) and using the $2\pi$-periodicity of $\varphi'$, each arc is an interval $(a, b)$ with $\theta_b < a < b < \theta_b + 2\pi$ and $\varphi'(a) = \varphi'(b) = \lambda$, and $E$ is disjoint from every arc up to a null set.

Fix an arc $(a, b)$ and an atom $s \in (a, b)$ with mass $m$, and let $\tau_s(\theta) = m/(2 \sin^2 \frac{\theta - s}{2})$.
The antiderivative $-m \cot\frac{\theta - s}{2}$ gives, since $a < s < b < a + 2\pi$,
\[
\int_{\theta_b}^{a} \tau_s + \int_{b}^{\theta_b + 2\pi} \tau_s
= m \Bigl( \cot\frac{b - s}{2} - \cot\frac{a - s}{2} \Bigr)
= 2 \sin\frac{b - a}{2} \sqrt{\tau_s(a) \tau_s(b)}.
\]
Since $E$ lies outside $(a, b)$, summing over the atoms $s$ in $(a, b)$ and applying the Cauchy--Schwarz inequality gives
\[
\sum_{s \in (a, b)} \int_E \tau_s
\le 2 \sin\frac{b - a}{2} \Bigl( \sum_{s} \tau_s(a) \Bigr)^{1/2} \Bigl( \sum_{s} \tau_s(b) \Bigr)^{1/2}
\le (b - a) \sqrt{\varphi'(a) \varphi'(b)} = \lambda (b - a).
\]
Here we used $2 \sin\frac{b - a}{2} \le b - a$ and $\sum_s \tau_s \le \varphi'$, which holds because all summands are nonnegative.
Every atom lies in exactly one arc, so summing over the arcs gives $\int_E \varphi' \le \lambda \sum (b - a) = \lambda |U|$.
\end{proof}

\begin{definition}[Slope distribution]
\label{def:slope}
For $n \ge 1$ and $t \in \R$ let
\[
S(t) = \frac{1}{2\pi} \bigl|\{\theta \in J : \varphi'(\theta) > tn\}\bigr|,
\qquad
I(t) = \int_0^t S(u)\, du.
\]
In Lean these are \texttt{slopeTail cfg n t} and \texttt{slopeCumul cfg n t}.
\end{definition}

\begin{lemma}[Properties of the slope distribution]
\label{lem:slope}
Let $n \ge 1$.
\begin{enumerate}
\item[(a)] For $t \ge 0$, $I(t) = \frac{1}{2\pi} \int_J \min(t, \varphi'(\theta)/n)\, d\theta$.
\item[(b)] $0 \le I(1) \le 1$.
\item[(c)] For $t > 0$, $I(t) \le 2t S(t)$.
\item[(d)] For $\gamma \ge 1$, $\sqrt{\gamma}\, I(1) \le I(\gamma)$.
\end{enumerate}
\end{lemma}

{\raggedright\noindent Lean declarations: \texttt{slopeCumul\us eq\us integral\us min}, \texttt{slopeCumul\us mem\us Icc}, \texttt{slopeCumul\us le\us two\us mul\us slopeTail}, and \texttt{slopeCumul\us ge\us sqrt}.\par}

\begin{proof}
(a) follows from Tonelli's theorem and the identity $\min(t, \varphi'/n) = \int_0^t \mathbf{1}\{\varphi' > un\}\, du$, and (b) follows from (a).
For (c), split the integral in (a) according to whether $\varphi' \le tn$ and apply Lemma~\ref{lem:cotcs} with $\lambda = tn$:
\[
2\pi I(t) = \frac{1}{n} \int_{\{\varphi' \le tn\}} \varphi' + t \, |\{\varphi' > tn\}|
\le 2t \, |\{\varphi' > tn\}| = 4\pi t S(t).
\]
For (d), $S$ is continuous by Lemma~\ref{lem:shape}(iii) (Lean: \texttt{slopeTail\us continuous}), so $I$ is continuously differentiable with $I' = S$ (Lean: \texttt{hasDerivAt\us slopeCumul}).
For $t \ge 1$,
\[
\frac{d}{dt} \frac{I(t)}{\sqrt{t}} = \frac{2t S(t) - I(t)}{2 t^{3/2}} \ge 0
\]
by (c).
Hence $I(\gamma)/\sqrt{\gamma} \ge I(1)$.
\end{proof}

Throughout the rest of the paper we write
\[
x = I(1) \in [0, 1].
\]
Equality in Lemma~\ref{lem:slope}(d) for all $\gamma \ge 1$ corresponds to the \emph{comparison ray} $I(s^2) = s x$; it determines the frequencies of the bands in Section~\ref{sec:coupled}.

\section{Oscillation losses and the single-cutoff bound}
\label{sec:warmup}

Fix $n \ge 1$, an atomic configuration $\mu$ with $N \le n$, and $\theta_0 \in \R$.
Let
\[
g(\theta) = \varphi(\theta) - n\theta - \theta_0,
\qquad
g'(\theta) = \varphi'(\theta) - n
\]
on each atom interval.
Let $E_- = \{\theta \in J : \varphi'(\theta) < n\}$ and $E_+ = \{\theta \in J : \varphi'(\theta) > n\}$.
By Lemma~\ref{lem:shape}(iii), $J \setminus (E_- \cup E_+)$ is finite, so
\begin{equation}
\label{eq:loss-split}
\frac{1}{2\pi} \int_J \cos g = 1 - L_- - L_+,
\qquad
L_\pm = \frac{1}{2\pi} \int_{E_\pm} (1 - \cos g).
\end{equation}
Upper bounds for the coefficient thus follow from lower bounds for the losses $L_\pm$.
On $E_-$ the phase $g$ decreases with $|g'| < n$; on $E_+$ it increases.

\begin{definition}
\label{def:H}
For $\Delta \in \R$ let $\psi(\Delta) = 2 \sin(\min\{\pi/2, \Delta/2\})$ and $H(\Delta) = \Delta - \psi(\Delta)$ (Lean: \texttt{oscPsi}, \texttt{oscH}).
\end{definition}

\begin{lemma}[Properties of $H$]
\label{lem:H}
\leavevmode
\begin{enumerate}
\item[(i)] $H(\Delta) = \Delta - 2 \sin(\Delta/2)$ for $\Delta \le \pi$, and $H(\Delta) = \Delta - 2$ for $\Delta \ge \pi$.
\item[(ii)] $H(0) = 0$, and $0 \le H(\Delta) \le \Delta$ for $\Delta \ge 0$; $H$ is nondecreasing and convex on $[0, \infty)$.
\item[(iii)] If $u_1 \le u_2$, then $\sin u_2 - \sin u_1 \le \psi(u_2 - u_1)$.
\end{enumerate}
\end{lemma}

\noindent Lean: \texttt{oscH\us eq\us sub\us two\us sin}, \texttt{oscH\us eq\us sub\us two}, \texttt{oscH\us zero}, \texttt{oscH\us nonneg}, \texttt{oscH\us le\us self}, \texttt{oscH\us monotoneOn}, \texttt{oscH\us convexOn}, and \texttt{sin\us sub\us sin\us le\us oscPsi}.

\begin{proof}
(i) and (ii) are elementary; on $[0, \pi]$, $H'(\Delta) = 1 - \cos(\Delta/2)$ is nondecreasing, and on $[\pi, \infty)$, $H' = 1$.
For (iii), if $u_2 - u_1 \ge \pi$ then $\psi(u_2 - u_1) = 2 \ge \sin u_2 - \sin u_1$.
Otherwise $\sin u_2 - \sin u_1 = 2 \cos\frac{u_1 + u_2}{2} \sin\frac{u_2 - u_1}{2} \le 2 \sin\frac{u_2 - u_1}{2}$.
\end{proof}

The basic mechanism is the following.
If $g$ is continuously differentiable and monotone on $[\alpha, \beta]$ and $\Delta = |g(\beta) - g(\alpha)|$, then the substitution $v = g(\theta)$ gives
\begin{equation}
\label{eq:monotone-phase}
\int_\alpha^\beta |g'| (1 - \cos g) = \Delta \mp \bigl(\sin g(\beta) - \sin g(\alpha)\bigr) \ge H(\Delta),
\end{equation}
with the sign $-$ if $g$ is nondecreasing and $+$ if $g$ is nonincreasing; the inequality is Lemma~\ref{lem:H}(iii).
We also use Jensen's inequality in the following padded form: if $H$ is convex on $[0, \infty)$ with $H(0) = 0$, $w_1, \dots, w_N \ge 0$, and $m \ge 1$ is an integer with $N \le m$, then
\begin{equation}
\label{eq:jensen-pad}
\sum_{i=1}^N H(w_i) \ge m \, H\Bigl(\frac{1}{m} \sum_{i=1}^N w_i\Bigr).
\end{equation}
This is Jensen's inequality for the $m$ points $w_1, \dots, w_N, 0, \dots, 0$ (Lean: \texttt{jensen\us pad\us fin} and \texttt{jensen\us pad\us two\us fin} in the coupled module).

\begin{proposition}[Sublevel loss]
\label{prop:sublevel}
$L_- \ge H(2\pi(1 - x))/(2\pi)$.
\end{proposition}

\noindent Lean: \texttt{sublevelLoss\us bound}.

\begin{proof}
By Lemma~\ref{lem:shape}(ii) with $\lambda = n$, $E_- \cap A_j = (c_L, c_R)$ for each $j$.
If $c_L < c_R$, then $0 < -g' = n - \varphi' < n$ on $(c_L, c_R)$, so $1 - \cos g \ge (|g'|/n)(1 - \cos g)$ there, and~\eqref{eq:monotone-phase} gives
\[
\int_{c_L}^{c_R} (1 - \cos g) \ge \frac{1}{n} \bigl(\Delta_j - (\sin g(c_L) - \sin g(c_R))\bigr) \ge \frac{1}{n} H(\Delta_j),
\qquad
\Delta_j = \int_{c_L}^{c_R} (n - \varphi').
\]
If $c_L = c_R$, set $\Delta_j = 0$.
By Lemma~\ref{lem:slope}(a), $n - \min(n, \varphi') = (n - \varphi')_+$ integrates to $2\pi n - 2\pi n x$, so
\begin{equation}
\label{eq:phase-drop}
\sum_{j} \Delta_j = \int_{E_-} (n - \varphi') = 2\pi n (1 - x).
\end{equation}
Since $N \le n$, \eqref{eq:jensen-pad} gives $\sum_j H(\Delta_j) \ge n H(2\pi(1 - x))$, and dividing by $2\pi n$ proves the claim.
\end{proof}

\begin{lemma}[Single-band superlevel oscillation]
\label{lem:single-band}
Let $\alpha < \beta$ and $M_0 > 0$.
Let $g$ be differentiable on $[\alpha, \beta]$ with $g'$ continuous, positive, and nonincreasing.
Then
\[
M_0 \, H\Bigl( \frac{1}{M_0} \int_\alpha^\beta \min(1, M_0 g') \Bigr) \le \int_\alpha^\beta (1 - \cos g).
\]
\end{lemma}

\noindent Lean: \texttt{osc\us compact\us antitone}.

\begin{proof}
For $\theta \in [\alpha, \beta]$ we have $\min(1, M_0 g'(\theta)) = \int_0^{M_0} g'(\theta) \mathbf{1}\{v g'(\theta) \le 1\}\, dv$.
For each $v \in [0, M_0]$, let $S_v = \{\theta \in [\alpha, \beta] : v g'(\theta) \le 1\}$ and $\Delta_v = \int_{S_v} g'(\theta)\, d\theta$.
Since $g'$ is continuous and nonincreasing, $S_v$ is either empty (in which case $\Delta_v = 0$ and $\int_{S_v} g'(1 - \cos g) = 0 = H(0)$) or a compact terminal subinterval $[\alpha_v, \beta]$ with $\alpha_v = \inf S_v$ (in which case $\Delta_v = g(\beta) - g(\alpha_v)$ and~\eqref{eq:monotone-phase} yields $\int_{S_v} g'(1 - \cos g) \ge H(\Delta_v)$).
Thus $\int_{S_v} g'(1 - \cos g) \ge H(\Delta_v)$ for every $v \in [0, M_0]$.
Since $\min(1, M_0 g') \le 1$, Tonelli's theorem gives
\[
\int_\alpha^\beta (1 - \cos g) \ge \int_\alpha^\beta \min(1, M_0 g')(1 - \cos g) \ge \int_0^{M_0} H(\Delta_v)\, dv.
\]
By Jensen's inequality on $[0, M_0]$, the right side is at least $M_0 H\bigl(\frac{1}{M_0} \int_0^{M_0} \Delta_v\, dv\bigr)$.
Moreover, Tonelli's theorem gives $\int_0^{M_0} \Delta_v\, dv = \int_\alpha^\beta \min(1, M_0 g')$.
\end{proof}

By the reflection $\theta \mapsto -\theta$, $g \mapsto -g(-\theta)$, the same bound holds when $g'$ is nondecreasing.
The Lean development extends both versions to open intervals, on which $g'$ may be unbounded, by exhaustion with compact subintervals and dominated convergence.
The cutoff $M_0$ is chosen through the following identity.

\begin{lemma}[Superlevel layer identity]
\label{lem:layer}
Let $s > 1$ and $\tau = 1/(s^2 - 1)$.
Then
\[
\int_{E_+} \min\Bigl(1, \frac{\tau}{n} g'\Bigr) = 2\pi\tau \bigl(I(s^2) - x\bigr).
\]
\end{lemma}

\noindent Lean: \texttt{superlevel\us integral\us min\us eq}.

\begin{proof}
On $E_+$, $\min(1, \tau(\varphi' - n)/n) = \tau(\min(s^2, \varphi'/n) - 1)$, because $1 + 1/\tau = s^2$.
On $J \setminus E_+$ we have $\varphi' \le n$, so $\min(s^2, \varphi'/n) = \min(1, \varphi'/n)$ there.
Hence the integral equals $\tau \int_J (\min(s^2, \varphi'/n) - \min(1, \varphi'/n)) = 2\pi\tau(I(s^2) - I(1))$ by Lemma~\ref{lem:slope}(a).
\end{proof}

\begin{proposition}[Superlevel loss at $\gamma = 100/9$]
\label{prop:superlevel}
If $x \ge 1/2$, then
\[
L_+ \ge \frac{3}{13}\, x - \frac{18}{91\pi}.
\]
\end{proposition}

\noindent Lean: \texttt{superlevelLoss\us bound}.

\begin{proof}
Let $\gamma = 100/9$, $s = 10/3$, $\tau = 1/(\gamma - 1) = 9/91$, and $M_0 = \tau/n$.
By Lemma~\ref{lem:shape}(ii), $E_+ \cap A_j$ is, up to at most one point, the union of a piece $(a, c_L)$ on which $g' > 0$ is nonincreasing and a piece $(c_R, b)$ on which $g' > 0$ is nondecreasing.
Apply Lemma~\ref{lem:single-band} to each of these $2N$ pieces, let $w_p = \frac{1}{M_0} \int_p \min(1, M_0 g')$ for each piece $p$, and let $W = \sum_p w_p$.
By Lemma~\ref{lem:layer} and Lemma~\ref{lem:slope}(d),
\[
M_0 W = 2\pi\tau\bigl(I(\gamma) - x\bigr) \ge 2\pi\tau(\sqrt{\gamma} - 1) x = 2\pi \cdot \frac{3}{13}\, x,
\]
so $W/(2n) \ge \frac{7}{3}\pi x \ge \frac{7}{6}\pi > \pi$.
Since $2N \le 2n$, \eqref{eq:jensen-pad} and Lemma~\ref{lem:H} give
\[
2\pi L_+ \ge M_0 \sum_p H(w_p) \ge 2n M_0 \, H\Bigl(\frac{W}{2n}\Bigr) = 2n M_0 \Bigl( \frac{W}{2n} - 2 \Bigr) = M_0 W - 4\tau.
\]
Hence $L_+ \ge \frac{3}{13} x - \frac{2\tau}{\pi} = \frac{3}{13} x - \frac{18}{91\pi}$.
\end{proof}

\begin{remark}[The $4M_0$ penalty]
\label{rem:penalty}
The constant $18/(91\pi) = 2\tau/\pi$ comes from the identity $H(w) = w - 2$ for $w \ge \pi$.
In effect, each of the two superlevel pieces of an atom interval pays an additive penalty of $2M_0$, for a total of $4M_0$ per atom interval and at most $4nM_0 = 4\tau$ overall.
This penalty does not use any information about the phase $g$ at the inner endpoints $c_L$ and $c_R$.
Section~\ref{sec:coupled} recovers half of it.
\end{remark}

\begin{theorem}[Single-cutoff estimate]
\label{thm:single-atomic}
For every atomic configuration $\mu$ with $N \le n$ and every $\theta_0 \in \R$,
\[
\frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} \cos\bigl(\varphi(\theta) - n\theta - \theta_0\bigr)\, d\theta \le \Csb.
\]
\end{theorem}

\noindent Lean: \texttt{atomic\us cos\us integral\us le\us exact}.

\begin{proof}
If $x \le 1/2$, then $2\pi(1 - x) \ge \pi$, and Proposition~\ref{prop:sublevel} gives $L_- \ge (1 - x) - 1/\pi$.
Since $L_+ \ge 0$, the integral is at most $x + 1/\pi \le 1/2 + 1/\pi \le \Csb$ (Lean: \texttt{half\us add\us inv\us pi\us le\us krzyzBoundExact}; numerically $1/2 + 1/\pi \approx 0.8183$).
If $x > 1/2$, then Lemma~\ref{lem:H}(i) gives $H(2\pi(1 - x)) = 2\pi(1 - x) - 2 \sin(\pi x)$.
Propositions~\ref{prop:sublevel} and~\ref{prop:superlevel} and~\eqref{eq:loss-split} then give
\[
\frac{1}{2\pi} \int \cos g \le \frac{10}{13}\, x + \frac{\sin(\pi x)}{\pi} + \frac{18}{91\pi}.
\]
On $[1/2, 1]$ the right side is maximized at $x^* = 1 - \arccos(10/13)/\pi \approx 0.7793603487$, where $\cos(\pi x^*) = -10/13$ and $\sin(\pi x^*) = \sqrt{69}/13$.
Its maximum value is $\Csb$ (Lean: \texttt{exact\us max\us bound}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}, first part]
We have $\Csb \ge 0$ (Lean: \texttt{krzyzBoundExact\us nonneg}), so Theorem~\ref{thm:single-atomic} and Proposition~\ref{prop:reduction} give $|a_n| \le \Csb$ (Lean: \texttt{krzyz\us uniform\us bound\us exact}).
The rational bound $\Csb < 86587/100000$ (Lean: \texttt{krzyzBoundExact\us lt\us rat}) follows from three facts:
\begin{itemize}
\item $\arccos(10/13) > 0.69315$, which holds because a degree-$6$ alternating Taylor bound gives $\cos(0.69315) > 10/13$;
\item $\sqrt{69} < 8.30663$;
\item $3.141592 < \pi < 3.141593$.
\end{itemize}
The comparison $\Cmb < \Csb$ is proved in Section~\ref{sec:schedule}.
\end{proof}

\section{Coupled inner crossings and the multi-band profile}
\label{sec:coupled}

\subsection{Band schedules and the profile}

\begin{definition}[Band schedule and profile]
\label{def:schedule}
For $s > 1$ let $\tau(s) = 1/(s^2 - 1)$, and for $s', s > 1$ let $c(s', s) = (s' - 1)(s - 1)/(s' + s)$ (Lean: \texttt{coupledBandTau}, \texttt{coupledBandFreq}).
A \emph{valid band schedule} with $K \ge 0$ bands is a sequence $s_0 > s_1 > \dots > s_K > 1$ such that $c_k := c(s_{k-1}, s_k) \le 1$ for $1 \le k \le K$ (Lean: \texttt{ValidBandSchedule K}).
Put $\tau_k = \tau(s_k)$ and $\delta_k = \tau_k - \tau_{k-1}$.
The \emph{profile} of the schedule and its derivative are
\begin{align}
\label{eq:profile}
F(x) &= \frac{s_K}{s_K + 1}\, x + \frac{\tau_0}{\pi} + \frac{1 + \tau_0}{\pi} \sin(\pi x)
+ \sum_{k=1}^K \frac{2\delta_k}{\pi} \sin\Bigl(\frac{c_k}{2} \pi x\Bigr),
\\
\label{eq:profile-deriv}
F'(x) &= \frac{s_K}{s_K + 1} + (1 + \tau_0) \cos(\pi x)
+ \sum_{k=1}^K \delta_k c_k \cos\Bigl(\frac{c_k}{2} \pi x\Bigr)
\end{align}
(Lean: \texttt{coupledMultiBandProfile}, \texttt{coupledMultiBandProfileDeriv}).
\end{definition}

The Lean development indexes the bands by $i \in \{0, \dots, K - 1\}$, corresponding to our $k = i + 1$, with $\tau(s_{i+1}) - \tau(s_i)$ in place of $\delta_{i+1}$; we use $1$-based band indices throughout the paper for readability.

\begin{lemma}[Elementary properties]
\label{lem:schedule}
For a valid band schedule:
\begin{enumerate}
\item[(i)] $0 < \tau_0 < \tau_1 < \dots < \tau_K$, so $\delta_k > 0$ for $1 \le k \le K$;
\item[(ii)] $0 < c_k \le 1$ for $1 \le k \le K$, and $c_k < c_{k-1}$ for $2 \le k \le K$;
\item[(iii)] $\tau(s)(s - 1) = 1/(s + 1)$ for $s > 1$, and $\delta_k c_k = \frac{1}{s_k + 1} - \frac{1}{s_{k-1} + 1}$ for $1 \le k \le K$.
\end{enumerate}
\end{lemma}

{\raggedright\noindent Lean declarations: \texttt{ValidBandSchedule.\allowbreak one\us lt}, \texttt{coupledBandTau\us pos}, \texttt{coupledBandTau\us lt\us of\us gt}, \texttt{coupledBandFreq\us pos}, and \texttt{coupledBandFreq\us lt\us of\us chain}; the identities in (iii) are used inside \texttt{multiband\us abel\us ray\us bound}.\par}

\begin{proof}
(i) is immediate.
For (ii), if $1 < c < b < a$, then $c(b, c) < c(a, b)$ by a direct computation.
For (iii), $\tau(s)(s - 1) = (s - 1)/(s^2 - 1)$, and
\[
\delta_k c_k = \frac{(s_{k-1}^2 - s_k^2)(s_{k-1} - 1)(s_k - 1)}{(s_k^2 - 1)(s_{k-1}^2 - 1)(s_{k-1} + s_k)} = \frac{s_{k-1} - s_k}{(s_k + 1)(s_{k-1} + 1)}. \qedhere
\]
\end{proof}

Fix $n \ge 1$, an atomic configuration with $N \le n$, $\theta_0$, and a valid band schedule, and let
\[
M_k = \frac{\tau_k}{n} \qquad (0 \le k \le K),
\]
so that $0 < M_0 < M_1 < \dots < M_K$.

\subsection{Base band with endpoint penalties and Fubini slices}

The single-band estimate of Lemma~\ref{lem:single-band} discards the boundary term in~\eqref{eq:monotone-phase}.
The following refinement keeps it at the inner endpoint.

\begin{lemma}[Base band]
\label{lem:base}
Let $a < b$, $M_0 > 0$, and let $g$ be differentiable on $(a, b)$ with $g'$ continuous and positive there.
\begin{enumerate}
\item[(i)] If $g'$ is nonincreasing on $(a, b)$ and $g$ is continuous on $(a, b]$, then
\[
\int_a^b \min(1, M_0 g') - M_0 \bigl(\sin g(b) + 1\bigr) \le \int_a^b \min(1, M_0 g') (1 - \cos g).
\]
\item[(ii)] If $g'$ is nondecreasing on $(a, b)$ and $g$ is continuous on $[a, b)$, then the same holds with the penalty $M_0 (1 - \sin g(a))$.
\end{enumerate}
\end{lemma}

\noindent Lean: \texttt{osc\us base\us compact\us antitone}, \texttt{osc\us base\us open\us antitone}, and \texttt{osc\us base\us open\us monotone}.

\begin{proof}
(i) First fix a compact subinterval $[\alpha, \beta] \subset (a, b)$.
As in Lemma~\ref{lem:single-band}, $\min(1, M_0 g'(\theta)) = \int_0^{M_0} g'(\theta) \mathbf{1}\{v g'(\theta) \le 1\}\, dv$ for $\theta \in [\alpha, \beta]$ (Lean: \texttt{slice\us measure\us mul\us eq}).
For each $v \in [0, M_0]$, let $S_v = \{\theta \in [\alpha, \beta] : v g'(\theta) \le 1\}$ and $\Delta_v = \int_{S_v} g'(\theta)\, d\theta$.
If $S_v = \emptyset$, then $\Delta_v = 0$, and since $\sin g(\beta) + 1 \ge 0$ we have
\[
\Delta_v - \bigl(\sin g(\beta) + 1\bigr) \le 0 = \int_{S_v} g'(1 - \cos g).
\]
If $S_v \ne \emptyset$, then because $g'$ is continuous and nonincreasing on $[\alpha, \beta]$, $S_v = [\alpha_v, \beta]$ with $\alpha_v = \inf S_v \in [\alpha, \beta]$, and~\eqref{eq:monotone-phase} gives
\[
\int_{S_v} g'(1 - \cos g) = \Delta_v - \bigl(\sin g(\beta) - \sin g(\alpha_v)\bigr) \ge \Delta_v - \bigl(\sin g(\beta) + 1\bigr).
\]
Integrating over $v \in [0, M_0]$ and applying Tonelli's theorem yields
\[
\int_\alpha^\beta \min(1, M_0 g') - M_0 \bigl(\sin g(\beta) + 1\bigr) \le \int_\alpha^\beta \min(1, M_0 g')(1 - \cos g).
\]
Now choose sequences $\alpha_m \downarrow a$ and $\beta_m \uparrow b$ with $a < \alpha_m < \beta_m < b$.
Since $0 \le \min(1, M_0 g') \le 1$ and $0 \le 1 - \cos g \le 2$ on $(a, b)$, dominated convergence passes both integrals to $(a, b)$, while continuity of $g$ at $b$ gives $\sin g(\beta_m) \to \sin g(b)$, proving~(i).
Part~(ii) follows from~(i) by the reflection $\theta \mapsto -\theta$, $g \mapsto -g(-\theta)$, using continuity of $g$ at $a$.
\end{proof}

\begin{lemma}[Fubini slices]
\label{lem:slice}
Let $a < b$ and $0 \le A < B$, and let $g$ be as in Lemma~\ref{lem:base}(i) or~(ii).
Put $w = \min(1, B g') - \min(1, A g')$.
Then
\[
(B - A) \, H\Bigl( \frac{1}{B - A} \int_a^b w \Bigr) \le \int_a^b w (1 - \cos g).
\]
\end{lemma}

{\raggedright\noindent Lean: \texttt{osc\us slice\us compact\us antitone}, \texttt{osc\us slice\us open\us antitone}, and \texttt{osc\us slice\us open\us monotone}.\par}

\begin{proof}
Fix a compact subinterval $[\alpha, \beta] \subset (a, b)$.
By \texttt{slice\us measure\us mul\us eq}, for every $u > 0$,
\[
\bigl(\max\{A, \min\{B, 1/u\}\} - A\bigr) u = \min(1, Bu) - \min(1, Au),
\]
so $w(\theta) = \int_A^B g'(\theta) \mathbf{1}\{v g'(\theta) \le 1\}\, dv$ on $[\alpha, \beta]$.
For each $v \in [A, B]$, let $S_v = \{\theta \in [\alpha, \beta] : v g'(\theta) \le 1\}$ and $\Delta_v = \int_{S_v} g'$.
Separating empty slices (where $0 = H(0)$) from nonempty compact subinterval slices (where~\eqref{eq:monotone-phase} applies, either directly or after reflection when $g'$ is nondecreasing) gives $\int_{S_v} g'(1 - \cos g) \ge H(\Delta_v)$.
Tonelli's theorem and Jensen's inequality on $[A, B]$ then give
\[
(B - A) \, H\Bigl( \frac{1}{B - A} \int_\alpha^\beta w \Bigr) \le \int_\alpha^\beta w (1 - \cos g).
\]
Exhausting $(a, b)$ by compact subintervals $[\alpha_m, \beta_m] \uparrow (a, b)$ and taking $m \to \infty$ via dominated convergence (since $0 \le w \le 1$) and continuity of $H$ proves the inequality on $(a, b)$.
\end{proof}

\subsection{The coupled per-arc estimate}

\begin{proposition}[Coupled multi-band loss on one atom interval]
\label{prop:per-arc}
Let $0 \le j < N$, let $E_-^j = E_- \cap A_j$ and $E_+^j = E_+ \cap A_j$, and let $\Delta_j = \int_{E_-^j} (n - \varphi')$.
There are numbers $w_{L,k}, w_{R,k} \ge 0$ ($1 \le k \le K$) with
\begin{equation}
\label{eq:per-arc-weights}
(M_k - M_{k-1})(w_{L,k} + w_{R,k}) = \int_{E_+^j} \bigl( \min(1, M_k g') - \min(1, M_{k-1} g') \bigr)
\end{equation}
and
\begin{multline}
\label{eq:per-arc}
\frac{1}{n} \bigl( (1 + \tau_0) H(\Delta_j) - \tau_0 \Delta_j \bigr)
+ \int_{E_+^j} \min(1, M_0 g') - 2M_0
+ \sum_{k=1}^K (M_k - M_{k-1}) \bigl( H(w_{L,k}) + H(w_{R,k}) \bigr)
\\
\le \int_{E_-^j} (1 - \cos g) + \int_{E_+^j} (1 - \cos g).
\end{multline}
\end{proposition}

\noindent Lean: \texttt{atomOpen\us coupled\us multiband\us loss}.

\begin{proof}
Write $A_j = (a, b)$, and apply Lemma~\ref{lem:shape}(ii) with $\lambda = n$ to obtain $a < c_L \le \theta_s \le c_R < b$.
Put $K_L = (a, c_L)$ and $K_R = (c_R, b)$.
Then $E_-^j = (c_L, c_R)$, and $E_+^j$ coincides with $K_L \cup K_R$ up to at most the point $\theta_s$.
On $K_L$, $g' > 0$ is nonincreasing; on $K_R$, $g' > 0$ is nondecreasing.

\emph{Superlevel part.}
On $E_+^j$ the weights telescope to $\min(1, M_K g') \le 1$, so
\[
\min(1, M_0 g') + \sum_{k=1}^K \bigl( \min(1, M_k g') - \min(1, M_{k-1} g') \bigr) \le 1
\]
(the inequality is \texttt{pointwise\us telescoping\us min}, proved via the telescoping identity).
Writing $w_k = \min(1, M_k g') - \min(1, M_{k-1} g')$, it follows that $\int_{E_+^j} (1 - \cos g)$ is bounded below by the sum of the base integral $\int_{E_+^j} \min(1, M_0 g')(1 - \cos g)$ and the band integrals $\sum_{k=1}^K \int_{E_+^j} w_k (1 - \cos g)$.
For each band, set $w_{L,k} = \frac{1}{M_k - M_{k-1}} \int_{K_L} w_k$ and define $w_{R,k}$ analogously on $K_R$; these are nonnegative and satisfy~\eqref{eq:per-arc-weights}.
Applying Lemma~\ref{lem:slice} on $K_L$ and on $K_R$ bounds the $k$-th band integral below by $(M_k - M_{k-1})(H(w_{L,k}) + H(w_{R,k}))$.
For the base band, Lemma~\ref{lem:base}(i) on $K_L$ (inner endpoint $c_L$) and Lemma~\ref{lem:base}(ii) on $K_R$ (inner endpoint $c_R$) give
\begin{equation}
\label{eq:base-coupled}
\int_{E_+^j} \min(1, M_0 g') (1 - \cos g)
\ge \int_{E_+^j} \min(1, M_0 g') - 2M_0 - M_0 \bigl( \sin g(c_L) - \sin g(c_R) \bigr).
\end{equation}

\emph{Case $c_L < c_R$.}
On $(c_L, c_R)$ we have $0 < -g' < n$, and~\eqref{eq:monotone-phase} gives
\begin{equation}
\label{eq:sub-coupled}
\int_{E_-^j} (1 - \cos g) \ge \frac{1}{n} \Bigl( \Delta_j - \bigl( \sin g(c_L) - \sin g(c_R) \bigr) \Bigr).
\end{equation}
Adding~\eqref{eq:base-coupled} and~\eqref{eq:sub-coupled}, the boundary terms combine to $-\frac{1 + \tau_0}{n} (\sin g(c_L) - \sin g(c_R))$, because $\frac{1}{n} + M_0 = \frac{1 + \tau_0}{n}$.
Since $g(c_R) \le g(c_L)$ and $g(c_L) - g(c_R) = \Delta_j$, Lemma~\ref{lem:H}(iii) gives $\sin g(c_L) - \sin g(c_R) \le \psi(\Delta_j) = \Delta_j - H(\Delta_j)$.
Therefore
\[
\frac{1}{n} \Delta_j - \frac{1 + \tau_0}{n} \bigl( \sin g(c_L) - \sin g(c_R) \bigr)
\ge \frac{1}{n} \bigl( (1 + \tau_0) H(\Delta_j) - \tau_0 \Delta_j \bigr),
\]
which together with the band bounds proves~\eqref{eq:per-arc}.

\emph{Case $c_L = c_R$.}
Then $E_-^j = \emptyset$ and $\Delta_j = 0$, the boundary terms in~\eqref{eq:base-coupled} cancel, and~\eqref{eq:per-arc} follows from~\eqref{eq:base-coupled} and the band bounds.
\end{proof}

\begin{remark}[Halving the penalty]
\label{rem:halving}
In Proposition~\ref{prop:superlevel} each of the pieces $K_L$ and $K_R$ pays up to $2M_0$.
In~\eqref{eq:base-coupled} the two pieces together pay $2M_0$ plus the boundary term $M_0(\sin g(c_L) - \sin g(c_R))$.
The sublevel identity~\eqref{eq:sub-coupled} contains the same boundary term with weight $1/n$.
The sublevel estimate of Proposition~\ref{prop:sublevel} already spends $\frac{1}{n} \psi(\Delta_j)$ on this term.
After coupling, the boundary term costs only an additional $\frac{\tau_0}{n} \psi(\Delta_j)$, which is absorbed by replacing $\frac{1}{n} H(\Delta_j)$ with $\frac{1}{n} ((1 + \tau_0) H(\Delta_j) - \tau_0 \Delta_j)$.
The additive penalty per atom interval thus drops from $4M_0$ to $2M_0$.
The price is the factor $1 + \tau_0$ in front of $\sin(\pi x)/\pi$ in the profile; Remark~\ref{rem:K0} shows that the trade is never unfavorable.
\end{remark}

\subsection{Summation over the atom intervals}

\begin{lemma}[Band masses]
\label{lem:band-masses}
Let $u_k = \tau_k (I(s_k^2) - x)$ for $0 \le k \le K$.
Then:
\begin{enumerate}
\item[(i)] $\int_{E_+} \min(1, M_k g') = 2\pi u_k$;
\item[(ii)] $u_k \ge x/(s_k + 1)$;
\item[(iii)] $u_0 \le u_1 \le \dots \le u_K$.
\end{enumerate}
\end{lemma}

\noindent Lean: steps in the proof of \texttt{atomic\us cos\us integral\us le\us coupledMultiBand}, using \texttt{superlevel\us integral\us min\us eq} and \texttt{slopeCumul\us ge\us sqrt}.

\begin{proof}
(i) is Lemma~\ref{lem:layer} with $s = s_k$.
For (ii), Lemma~\ref{lem:slope}(d) with $\gamma = s_k^2$ gives $I(s_k^2) \ge s_k x$, so $u_k \ge \tau_k (s_k - 1) x = x/(s_k + 1)$ by Lemma~\ref{lem:schedule}(iii).
For (iii), $2\pi(u_k - u_{k-1}) = \int_{E_+} (\min(1, M_k g') - \min(1, M_{k-1} g')) \ge 0$ because $M_k > M_{k-1}$.
\end{proof}

\begin{proposition}[Aggregate loss]
\label{prop:aggregate}
With $u_k$ as in Lemma~\ref{lem:band-masses} and $L = L_- + L_+$,
\[
L \ge \frac{(1 + \tau_0) H(2\pi(1 - x))}{2\pi} - \tau_0 (1 - x) - \frac{\tau_0}{\pi}
+ u_0 + \sum_{k=1}^K \frac{\delta_k}{\pi} H\Bigl( \frac{\pi (u_k - u_{k-1})}{\delta_k} \Bigr).
\]
\end{proposition}

\noindent Lean: steps in the proof of \texttt{atomic\us cos\us integral\us le\us coupledMultiBand}, using \texttt{atomOpen\us coupled\us multiband\us loss}, \texttt{jensen\us pad\us fin}, and \texttt{jensen\us pad\us two\us fin}.

\begin{proof}
Sum~\eqref{eq:per-arc} over $0 \le j < N$.
The right sides add up to $2\pi L$, since the atom intervals cover $J$ up to finitely many points.
On the left:
\begin{itemize}
\item By~\eqref{eq:phase-drop} and~\eqref{eq:jensen-pad} with $N \le n$, $\sum_j \frac{1}{n} ((1 + \tau_0) H(\Delta_j) - \tau_0 \Delta_j) \ge (1 + \tau_0) H(2\pi(1 - x)) - 2\pi\tau_0 (1 - x)$.
\item By Lemma~\ref{lem:band-masses}(i), $\sum_j \int_{E_+^j} \min(1, M_0 g') = 2\pi u_0$.
\item The penalties add up to $2NM_0 = 2N\tau_0/n \le 2\tau_0$.
\item For each band $k$, the $2N$ numbers $w_{L,k}, w_{R,k}$ have sum $W_k$ with $(M_k - M_{k-1}) W_k = 2\pi(u_k - u_{k-1})$ by~\eqref{eq:per-arc-weights} and Lemma~\ref{lem:band-masses}(i).
Since $2N \le 2n$, \eqref{eq:jensen-pad} gives
\[
(M_k - M_{k-1}) \sum_j \bigl( H(w_{L,k}) + H(w_{R,k}) \bigr) \ge \frac{\delta_k}{n} \cdot 2n \, H\Bigl( \frac{W_k}{2n} \Bigr) = 2\delta_k \, H\Bigl( \frac{\pi(u_k - u_{k-1})}{\delta_k} \Bigr),
\]
using $M_k - M_{k-1} = \delta_k/n$.
\end{itemize}
Dividing by $2\pi$ gives the claim.
\end{proof}

\subsection{Abel summation onto the comparison ray}

\begin{lemma}[Subgradient of $H$]
\label{lem:subgradient}
If $\Delta \ge 0$ and $\Delta_0 \in [0, \pi]$, then $H(\Delta) \ge H(\Delta_0) + (1 - \cos(\Delta_0/2))(\Delta - \Delta_0)$.
\end{lemma}

\noindent Lean: \texttt{oscH\us subgradient\us of\us le\us pi}.

\begin{proof}
On $[0, \pi]$, $H$ is differentiable with $H'(\Delta_0) = 1 - \cos(\Delta_0/2)$, and $H$ is convex on $[0, \infty)$ by Lemma~\ref{lem:H}(ii).
\end{proof}

\begin{lemma}[Abel summation]
\label{lem:abel}
Let $K \ge 0$, let $d_0, \dots, d_K \ge 0$, and let $\beta_1, \dots, \beta_K \in [0, 1]$ satisfy $\beta_k \le \beta_{k-1}$ for $2 \le k \le K$.
Then $d_0 + \sum_{k=1}^K \beta_k (d_k - d_{k-1}) \ge 0$.
\end{lemma}

\noindent Lean: \texttt{abel\us diff\us nonneg}.

\begin{proof}
If $K = 0$, the sum reduces to $d_0 \ge 0$.
If $K \ge 1$, summation by parts rewrites it as $(1 - \beta_1) d_0 + \sum_{k=1}^{K-1} (\beta_k - \beta_{k+1}) d_k + \beta_K d_K$, in which every term is nonnegative.
\end{proof}

\begin{proposition}[Abel ray bound]
\label{prop:abel-ray}
Let $x \in [0, 1]$, and let $u_0 \le u_1 \le \dots \le u_K$ satisfy $u_k \ge u_k^* := x/(s_k + 1)$.
Then
\[
u_0 + \sum_{k=1}^K \frac{\delta_k}{\pi} H\Bigl( \frac{\pi(u_k - u_{k-1})}{\delta_k} \Bigr)
\ge \frac{x}{s_K + 1} - \sum_{k=1}^K \frac{2\delta_k}{\pi} \sin\Bigl( \frac{c_k}{2} \pi x \Bigr).
\]
\end{proposition}

\noindent Lean: \texttt{multiband\us abel\us ray\us bound}.

\begin{proof}
By Lemma~\ref{lem:schedule}(iii), the ray increments satisfy $u_k^* - u_{k-1}^* = \delta_k c_k x$.
Put $D_k = \pi(u_k - u_{k-1})/\delta_k \ge 0$ and $D_k^* = \pi c_k x \in [0, \pi]$.
Lemma~\ref{lem:subgradient} with slope $\beta_k = 1 - \cos(c_k \pi x/2)$ gives
\[
\frac{\delta_k}{\pi} H(D_k) \ge \frac{\delta_k}{\pi} H(D_k^*) + \beta_k \bigl( (u_k - u_{k-1}) - (u_k^* - u_{k-1}^*) \bigr).
\]
Since $c_k \pi x/2 \in [0, \pi/2]$ and $c_k$ decreases in $k$ (Lemma~\ref{lem:schedule}(ii)), we have $\beta_k \in [0, 1]$ for $1 \le k \le K$ and $\beta_k \le \beta_{k-1}$ for $2 \le k \le K$.
With $d_k = u_k - u_k^* \ge 0$, Lemma~\ref{lem:abel} yields
\[
u_0 + \sum_{k=1}^K \frac{\delta_k}{\pi} H(D_k) \ge u_0^* + \sum_{k=1}^K \frac{\delta_k}{\pi} H(\pi c_k x).
\]
Finally, $H(\pi c_k x) = \pi c_k x - 2 \sin(c_k \pi x/2)$ by Lemma~\ref{lem:H}(i), and $u_0^* + x \sum_k \delta_k c_k = x/(s_K + 1)$ by telescoping.
\end{proof}

\subsection{The main estimate}

\begin{theorem}[Coupled multi-band estimate]
\label{thm:coupled}
For every valid band schedule, every atomic configuration $\mu$ with $N \le n$, and every $\theta_0 \in \R$,
\[
\frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} \cos\bigl(\varphi(\theta) - n\theta - \theta_0\bigr)\, d\theta
\le F\bigl( \max\{1/2, I(1)\} \bigr).
\]
\end{theorem}

\noindent Lean: \texttt{atomic\us cos\us integral\us le\us coupledMultiBand}.

\begin{proof}
By~\eqref{eq:loss-split}, the integral equals $1 - L$.
Lemma~\ref{lem:band-masses} shows that the $u_k$ satisfy the hypotheses of Proposition~\ref{prop:abel-ray}, with $x = I(1) \in [0, 1]$ by Lemma~\ref{lem:slope}(b).
Combining Propositions~\ref{prop:aggregate} and~\ref{prop:abel-ray},
\begin{multline*}
1 - L \le 1 - \frac{(1 + \tau_0) H(2\pi(1 - x))}{2\pi} + \tau_0 (1 - x) + \frac{\tau_0}{\pi}
\\
- \frac{x}{s_K + 1} + \sum_{k=1}^K \frac{2\delta_k}{\pi} \sin\Bigl( \frac{c_k}{2} \pi x \Bigr).
\end{multline*}
If $x \ge 1/2$, then $2\pi(1 - x) \le \pi$ and $H(2\pi(1 - x)) = 2\pi(1 - x) - 2 \sin(\pi x)$.
The right side then simplifies to exactly $F(x)$, because $1 - (1 - x) - x/(s_K + 1) = \frac{s_K}{s_K + 1} x$.
If $x < 1/2$, then $H(2\pi(1 - x)) = 2\pi(1 - x) - 2$, and the right side equals
\[
\frac{s_K}{s_K + 1}\, x + \frac{\tau_0}{\pi} + \frac{1 + \tau_0}{\pi} + \sum_{k=1}^K \frac{2\delta_k}{\pi} \sin\Bigl( \frac{c_k}{2} \pi x \Bigr).
\]
Every term is nondecreasing in $x \in [0, 1/2]$ (all arguments $c_k \pi x/2$ lie in $[0, \pi/4]$).
Since $\sin(\pi/2) = 1$, the value at $x = 1/2$ is $F(1/2)$.
\end{proof}

\begin{lemma}[Tangent bound]
\label{lem:tangent}
For a valid band schedule and $x, x_0 \in [0, 1]$, $F(x) \le F(x_0) + F'(x_0)(x - x_0)$.
\end{lemma}

\noindent Lean: \texttt{coupledMultiBandProfile\us le\us tangent} (via \texttt{sin\us le\us tangent\us Icc}).

\begin{proof}
The linear term is exact.
The function $\sin$ is concave on $[0, \pi]$, so $\sin\theta \le \sin\theta_0 + \cos\theta_0 (\theta - \theta_0)$ for $\theta, \theta_0 \in [0, \pi]$.
Apply this to $\pi x$ and to each $c_k \pi x/2 \in [0, \pi/2]$, and use $1 + \tau_0 > 0$ and $\delta_k > 0$.
\end{proof}

\begin{corollary}[Tangent form]
\label{cor:tangent}
For every valid band schedule, every $x_0 \in [1/2, 1]$, every atomic configuration $\mu$ with $N \le n$, and every $\theta_0 \in \R$,
\[
\frac{1}{2\pi} \int_{t_0}^{t_0 + 2\pi} \cos\bigl(\varphi(\theta) - n\theta - \theta_0\bigr)\, d\theta
\le F(x_0) + \max\Bigl\{ F'(x_0) \Bigl(\frac12 - x_0\Bigr),\ F'(x_0)(1 - x_0) \Bigr\}.
\]
\end{corollary}

\noindent Lean: \texttt{atomic\us cos\us integral\us le\us coupledMultiBand\us tangent}.

\begin{proof}
Let $y = \max\{1/2, I(1)\} \in [1/2, 1]$.
By Theorem~\ref{thm:coupled} and Lemma~\ref{lem:tangent}, the integral is at most $F(x_0) + F'(x_0)(y - x_0)$.
If $F'(x_0) \ge 0$, then $F'(x_0)(y - x_0) \le F'(x_0)(1 - x_0)$.
Otherwise $F'(x_0)(y - x_0) \le F'(x_0)(1/2 - x_0)$.
\end{proof}

\begin{remark}[Comparison with the warm-up]
\label{rem:K0}
For $K = 0$ and $s_0 = 10/3$ (so $\tau_0 = 9/91$), the profile is $F(x) = \frac{10}{13} x + \frac{9}{91\pi} + \frac{100}{91\pi} \sin(\pi x)$.
This lies below the bound $\frac{10}{13} x + \frac{\sin(\pi x)}{\pi} + \frac{18}{91\pi}$ of Theorem~\ref{thm:single-atomic} by $\frac{9}{91\pi}(1 - \sin(\pi x)) \ge 0$.
Thus, on $[1/2, 1]$, the coupling alone never weakens the single-cutoff estimate.
The difference vanishes at $x = 1/2$ and is positive on $(1/2, 1]$.
\end{remark}

\section{The schedule and the certified enclosure}
\label{sec:schedule}

\subsection{The schedule}

The Lean development uses the eleven cutoffs
\begin{equation}
\label{eq:cutoffs}
(s_0, \dots, s_{10}) = \Bigl( \frac72, \frac{13}{4}, 3, \frac{14}{5}, \frac{13}{5}, \frac{12}{5}, \frac{11}{5}, 2, \frac{9}{5}, \frac{31}{20}, \frac{27}{20} \Bigr)
\end{equation}
giving $K = 10$ bands (Lean: \texttt{krzyzMultiBandCutoffs}), together with the basepoint $x_0 = 29753/40000 = 0.743825$ (\texttt{krzyzMultiBandBasepoint}).
The schedule is strictly decreasing with $s_{10} > 1$, and each $c_k \le 1$ is checked by \texttt{norm\us num}; this is formalized as \texttt{krzyzMultiBandSchedule} of type \texttt{ValidBandSchedule 10}.
Table~\ref{tab:schedule} lists the derived quantities.
The linear coefficient of the profile is $s_{10}/(s_{10} + 1) = 27/47$, the coefficient of $\sin(\pi x)/\pi$ is $1 + \tau_0 = 49/45$, and $\sum_k \delta_k c_k = 1/(s_{10} + 1) - 1/(s_0 + 1) = 20/47 - 2/9 = 86/423$.
With these values,~\eqref{eq:profile} becomes~\eqref{eq:profile-intro}, and the constant $\Cmb$ of~\eqref{eq:Cmb} is \texttt{krzyzMultiBandExact}.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{The band schedule. Here $\tau_k = 1/(s_k^2 - 1)$, $\delta_k = \tau_k - \tau_{k-1}$, $c_k = (s_{k-1} - 1)(s_k - 1)/(s_{k-1} + s_k)$, and the last column lists the arguments $\alpha_k = c_k x_0 / 2$ at which $\sin(\pi\alpha_k)$ and $\cos(\pi\alpha_k)$ are enclosed.}
\label{tab:schedule}
\begin{tabular}{@{}rllllll@{}}
\toprule
$k$ & $s_k$ & $\tau_k$ & $\delta_k$ & $c_k$ & $\delta_k c_k$ & $\alpha_k = c_k x_0/2$ \\
\midrule
$0$ & $7/2$ & $4/45$ & -- & -- & -- & -- \\
$1$ & $13/4$ & $16/153$ & $4/255$ & $5/6$ & $2/153$ & $29753/96000$ \\
$2$ & $3$ & $1/8$ & $25/1224$ & $18/25$ & $1/68$ & $267777/1000000$ \\
$3$ & $14/5$ & $25/171$ & $29/1368$ & $18/29$ & $1/76$ & $267777/1160000$ \\
$4$ & $13/5$ & $25/144$ & $25/912$ & $8/15$ & $5/342$ & $29753/150000$ \\
$5$ & $12/5$ & $25/119$ & $625/17136$ & $56/125$ & $5/306$ & $208271/1250000$ \\
$6$ & $11/5$ & $25/96$ & $575/11424$ & $42/115$ & $5/272$ & $624813/4600000$ \\
$7$ & $2$ & $1/3$ & $7/96$ & $2/7$ & $1/48$ & $29753/280000$ \\
$8$ & $9/5$ & $25/56$ & $19/168$ & $4/19$ & $1/42$ & $29753/380000$ \\
$9$ & $31/20$ & $400/561$ & $8375/31416$ & $44/335$ & $25/714$ & $327283/6700000$ \\
$10$ & $27/20$ & $400/329$ & $92800/184569$ & $77/1160$ & $80/2397$ & $2290981/92800000$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Rational enclosures of sine and cosine}

For $u \ge 0$ the alternating Taylor bounds
\begin{align*}
\sin u &\le u - \frac{u^3}{6} + \frac{u^5}{120} - \frac{u^7}{5040} + \frac{u^9}{362880},
\\
\cos u &\ge 1 - \frac{u^2}{2} + \frac{u^4}{24} - \frac{u^6}{720},
\\
\cos u &\le 1 - \frac{u^2}{2} + \frac{u^4}{24} - \frac{u^6}{720} + \frac{u^8}{40320}
\end{align*}
hold (Lean: \texttt{sin\us le\us nonic}, \texttt{cos\us ge\us sextic}, \texttt{cos\us le\us octic}).
They are proved by repeated integration of nonnegative derivatives.
Mathlib provides $3.141592 < \pi < 3.141593$ (\texttt{Real.\allowbreak pi\us gt\us d6} and \texttt{Real.\allowbreak pi\us lt\us d6}).

\begin{lemma}[Enclosure of $\sin(\pi\alpha)$ and $\cos(\pi\alpha)$]
\label{lem:enclosure}
Let $\alpha > 0$, and let $u_{\mathrm{lo}}, u_{\mathrm{hi}}$ satisfy $0 \le u_{\mathrm{lo}} \le 3.141592\,\alpha$ and $3.141593\,\alpha \le u_{\mathrm{hi}} \le 3/2$.
Then $\sin(\pi\alpha)$ is at most the degree-$9$ polynomial above evaluated at $u_{\mathrm{hi}}$.
Moreover, $\cos(\pi\alpha)$ is at least the degree-$6$ polynomial evaluated at $u_{\mathrm{hi}}$ and at most the degree-$8$ polynomial evaluated at $u_{\mathrm{lo}}$.
\end{lemma}

\noindent Lean: \texttt{sin\us cos\us pi\us mul\us bounds}.

\begin{proof}
We have $u_{\mathrm{lo}} \le \pi\alpha \le u_{\mathrm{hi}} \le 3/2 < \pi/2$.
On $[0, \pi/2]$, $\sin$ is increasing and $\cos$ is decreasing.
\end{proof}

\subsection{Evaluation at the basepoint}

The basepoint term is reflected: $\sin(\pi x_0) = \sin(\pi y_0)$ and $\cos(\pi x_0) = -\cos(\pi y_0)$ with $y_0 = 1 - x_0 = 10247/40000$.
Substituting Table~\ref{tab:schedule} into~\eqref{eq:profile} and~\eqref{eq:profile-deriv} gives
\begin{align*}
F(x_0) &= \frac{27}{47} \cdot \frac{29753}{40000}
+ \frac{1}{\pi} \Bigl( \frac{4}{45} + \frac{49}{45} \sin(\pi y_0) + \sum_{k=1}^{10} 2\delta_k \sin(\pi\alpha_k) \Bigr),
\\
F'(x_0) &= \frac{27}{47} - \frac{49}{45} \cos(\pi y_0) + \sum_{k=1}^{10} \delta_k c_k \cos(\pi\alpha_k).
\end{align*}
For each of the eleven arguments $y_0, \alpha_1, \dots, \alpha_{10}$, Table~\ref{tab:enclosures} lists the exact terminating-decimal rationals $u_{\mathrm{lo}}, u_{\mathrm{hi}}, s_{\mathrm{hi}}, c_{\mathrm{lo}}, c_{\mathrm{hi}}$ used in \texttt{CoupledNumericBound.lean}: every row satisfies the hypotheses of Lemma~\ref{lem:enclosure} together with $\sin(\pi\alpha) \le s_{\mathrm{hi}}$ and $c_{\mathrm{lo}} \le \cos(\pi\alpha) \le c_{\mathrm{hi}}$ via the outward-rounded Taylor bounds of Lemma~\ref{lem:enclosure}.
All eleven arguments satisfy $\pi\alpha < 1$, well inside $[0, 3/2]$.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{Exact rational certificate enclosures for the eleven arguments $\alpha \in \{y_0, \alpha_1, \dots, \alpha_{10}\}$ used in \texttt{CoupledNumericBound.lean}. Every entry is an exact terminating decimal rational (equal to the corresponding reduced fraction in Lean, e.g.\ $0.8047973 = 8047973/10^7$ and $0.8047976 = 1005997/1250000$), satisfying $u_{\mathrm{lo}} \le 3.141592\,\alpha < \pi\alpha < 3.141593\,\alpha \le u_{\mathrm{hi}} \le 3/2$, $\sin(\pi\alpha) \le s_{\mathrm{hi}}$, and $c_{\mathrm{lo}} \le \cos(\pi\alpha) \le c_{\mathrm{hi}}$.}
\label{tab:enclosures}
\begin{tabular}{@{}llllll@{}}
\toprule
$\alpha$ & $u_{\mathrm{lo}}$ & $u_{\mathrm{hi}}$ & $s_{\mathrm{hi}}$ & $c_{\mathrm{lo}}$ & $c_{\mathrm{hi}}$ \\
\midrule
$y_0$ & $0.8047973$ & $0.8047976$ & $0.72069035$ & $0.69325278$ & $0.69325737$ \\
$\alpha_{1}$ & $0.9736644$ & $0.9736648$ & $0.82695190$ & $0.56225287$ & $0.56227325$ \\
$\alpha_{2}$ & $0.8412460$ & $0.8412464$ & $0.74547448$ & $0.66652801$ & $0.66653454$ \\
$\alpha_{3}$ & $0.7252121$ & $0.7252124$ & $0.66329441$ & $0.74835666$ & $0.74835877$ \\
$\alpha_{4}$ & $0.6231452$ & $0.6231455$ & $0.58359234$ & $0.81204622$ & $0.81204697$ \\
$\alpha_{5}$ & $0.5234420$ & $0.5234422$ & $0.49986440$ & $0.86610354$ & $0.86610379$ \\
$\alpha_{6}$ & $0.4267190$ & $0.4267192$ & $0.41388643$ & $0.91032849$ & $0.91032861$ \\
$\alpha_{7}$ & $0.3338278$ & $0.3338280$ & $0.32766210$ & $0.94479497$ & $0.94479505$ \\
$\alpha_{8}$ & $0.2459783$ & $0.2459785$ & $0.24350549$ & $0.96989951$ & $0.96989957$ \\
$\alpha_{9}$ & $0.1534611$ & $0.1534612$ & $0.15285957$ & $0.98824792$ & $0.98824794$ \\
$\alpha_{10}$ & $0.0775574$ & $0.0775575$ & $0.07747977$ & $0.99699392$ & $0.99699394$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Certified enclosure]
\label{prop:enclosure}
The following hold:
\begin{align*}
F(x_0) &< \frac{1124832045306092803}{1322036325973440000} \approx 0.8508329334,
\\[6pt]
-\frac{4658772779}{1912806000000000} &\le F'(x_0) \le \frac{2844674057}{956403000000000},
\end{align*}
where the two bounds on $F'(x_0)$ are approximately $-2.4356 \times 10^{-6}$ and $2.9743 \times 10^{-6}$.
Consequently $\Cmb < 85084/100000 < 851/1000$.
\end{proposition}

\noindent Lean: \texttt{krzyzMultiBandExact\us lt\us rat} and \texttt{krzyzMultiBandExact\us lt\us three\us digit}.

\begin{proof}
All coefficients of the sines in $F(x_0)$ are positive.
Substituting the exact upper bounds $s_{\mathrm{hi}}$ from Table~\ref{tab:enclosures} into the bracketed sum bounds it above by
\[
\frac{22396840029678403}{16832692800000000} \approx 1.3305559779.
\]
Dividing by $\pi > 3.141592$ gives the bound on $F(x_0)$.
The lower bound on $F'(x_0)$ substitutes $c_{\mathrm{hi}}$ for $\cos(\pi y_0)$ and $c_{\mathrm{lo}}$ for $\cos(\pi\alpha_k)$ ($1 \le k \le 10$); the upper bound on $F'(x_0)$ uses the reverse choices.
Since $\frac12 - x_0 = -\frac{9753}{40000}$ and $1 - x_0 = \frac{10247}{40000}$,
\begin{align*}
F(x_0) + F'(x_0) \Bigl( \frac12 - x_0 \Bigr)
&< \frac{1124832045306092803}{1322036325973440000} + \frac{4658772779}{1912806000000000} \cdot \frac{9753}{40000},
\\[6pt]
F(x_0) + F'(x_0) (1 - x_0)
&< \frac{1124832045306092803}{1322036325973440000} + \frac{2844674057}{956403000000000} \cdot \frac{10247}{40000}.
\end{align*}
The right sides are approximately $0.8508335273$ and $0.8508336954$.
Both are below $0.85084$, as verified exactly by \texttt{norm\us num}, so $\Cmb < 85084/100000$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have $\Cmb \ge 0$ (Lean: \texttt{krzyzMultiBandExact\us nonneg}).
Corollary~\ref{cor:tangent}, applied with the schedule~\eqref{eq:cutoffs} and $x_0 = 29753/40000 \in [1/2, 1]$, verifies the hypothesis of Proposition~\ref{prop:reduction} with $C = \Cmb$.
Hence $|a_n| \le \Cmb$ for every $n \ge 1$, and Proposition~\ref{prop:enclosure} gives the rational bounds.
The case $n = 8$ is a specialization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}, second part]
The Lean proof of $\Cmb < \Csb$ (\texttt{krzyzMultiBandExact\us lt\us krzyzBoundExact}) combines $\Cmb < 851/1000$ with $\Csb > 86/100$.
For the latter,
\[
91\pi \Csb = 70\pi - 70 \arccos(10/13) + 7\sqrt{69} + 18,
\]
and the right side exceeds $91\pi \cdot 0.86$ by the following bounds:
\begin{itemize}
\item $\arccos(10/13) < 7/10$, which holds because a degree-$4$ Taylor bound gives $\cos(7/10) < 10/13$;
\item $\sqrt{69} > 83/10$;
\item $3.141592 < \pi < 3.141593$. \qedhere
\end{itemize}
\end{proof}

\subsection{Floating-point values and remarks}

The following values are floating-point evaluations given for orientation; they are not used in the proofs:
\begin{align*}
F(x_0) &\approx 0.8508327694, & F'(x_0) &\approx -1.8452 \times 10^{-6},
\\
T(1/2) &\approx 0.8508332193, & T(1) &\approx 0.8508322968,
\\
F(1/2) &\approx 0.7620023772, & F(1) &\approx 0.7923268688,
\end{align*}
where $T(y) = F(x_0) + F'(x_0)(y - x_0)$ is the tangent line.
Since $F'(x_0) < 0$ numerically, the maximum in~\eqref{eq:Cmb} is attained at $y = 1/2$, and $\Cmb = T(1/2)$; the formal proof does not use the sign of $F'(x_0)$.
By Lemma~\ref{lem:tangent}, $\max_{[1/2, 1]} F \le \Cmb$.
Since $\max_{[1/2,1]} F \ge F(x_0)$, the loss caused by passing from $F$ to its tangent line is at most $\Cmb - F(x_0) \approx 4.5 \times 10^{-7}$.

\begin{remark}[Structure of the profile and cubic band-gain ceiling]
\label{rem:diminishing}
For $s > 1$ let $F_0(x; s) = \frac{s}{s + 1} x + \frac{\tau(s)}{\pi} + \frac{1 + \tau(s)}{\pi} \sin(\pi x)$ be the profile of the schedule with $K = 0$ and $s_0 = s$.
Rewriting the linear coefficient of~\eqref{eq:profile} with Lemma~\ref{lem:schedule}(iii) and using $H(y) = y - 2\sin(y/2)$ for $y \in [0, \pi]$, one obtains, for every valid band schedule and $x \in [0, 1]$,
\[
F(x) = F_0(x; s_0) - \sum_{k=1}^K \frac{\delta_k}{\pi} H(\pi c_k x).
\]
For $K = 0$ the band sum is empty and the gain is $0$.
Since $\sin v \ge v - v^3/6$ for $v \ge 0$, we have $H(y) \le y^3/24$.
Hence band $k$ lowers the profile below $F_0(\cdot\,; s_0)$ by at most $\delta_k \pi^2 c_k^3 x^3/24$.
This gain is cubic in the frequency $c_k$, whereas the first-order quantities $\delta_k c_k$ telescope to $1/(s_K + 1) - 1/(s_0 + 1)$.
Consequently, for fixed endpoints $s_0 > s_K > 1$ and $K \ge 1$, the total gain below $F_0(x; s_0)$ is bounded by
\[
\frac{\pi^2 x^3}{24} \Bigl(\max_{1 \le k \le K} c_k^2\Bigr) \Bigl(\frac{1}{s_K + 1} - \frac{1}{s_0 + 1}\Bigr)
\le \frac{\pi^2}{24} \Bigl(\frac{1}{s_K + 1} - \frac{1}{s_0 + 1}\Bigr),
\]
independently of the number of bands.
For the schedule of Table~\ref{tab:schedule}, numerically $F_0(x_0; 7/2) - F(x_0) \approx 0.00579$, while the cubic bound gives $\frac{\pi^2 x_0^3}{24} \sum_{k=1}^{10} \delta_k c_k^3 \approx 0.00595$.
This remark is not formalized and is not used in the proofs.
We have not attempted to optimize the schedule and make no claim about the best constant attainable by this method.
\end{remark}

\section{Formal verification and reproducibility}
\label{sec:verification}

The complete proof is formalized in Lean~4 (\texttt{v4.35.0}) with Mathlib, under the namespace \texttt{TruthMines.\allowbreak KrzyzUniformBound} (top-level theorem module \texttt{TruthMines.\allowbreak KrzyzUniformBound.\allowbreak KrzyzUniformBound}) of the source repository \nolinkurl{tomato414941/truth-mines}\footnote{\raggedright\url{https://github.com/tomato414941/truth-mines/tree/e649778b2eb45d879d1a6654f5ca518d8cf9a4c3}} at commit \texttt{e649778}.
The single-cutoff bound of Theorem~\ref{thm:single} was previously packaged as a standalone Lean repository \nolinkurl{truth-mines/krzyz-uniform-bound}\footnote{\raggedright\url{https://github.com/truth-mines/krzyz-uniform-bound/tree/5226a3e129c790977812b437ae7e06d0161bdffa}} (commit \texttt{5226a3e}).
It is registered in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-03-000074} (version~1).\footnote{\raggedright\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000074&version=1}}
Version~1 of that entry certifies the single-cutoff bound only.
The coupled multi-band bound of Theorem~\ref{thm:main} is formalized in the source repository at the commit above, and an update of the Palomar entry to version~2 is planned.

\subsection{Trust boundary and module organization}

Every theorem uses only Lean's three standard axioms, namely \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \texttt{native\us decide}.
All numerical facts, including the enclosures of Section~\ref{sec:schedule}, are proved inside Lean from exact rational arithmetic (\texttt{norm\us num} and \texttt{linarith}) together with Mathlib's enclosure of $\pi$; no floating-point computation enters the proof.
The headline statements quantify over all $f \colon \mathbb{C} \to \mathbb{C}$ that are complex differentiable, nonvanishing, and bounded by $1$ in modulus on \texttt{Metric.ball 0 1}.
They bound \texttt{iteratedDeriv n f 0 / n!} for all $n \ge 1$, so values of $f$ outside the disk play no role.
The module \texttt{Questions.lean} packages four frontier propositions together with their proofs (such as \texttt{krzyzUniformBoundMultiBandExact\us proved}):
\begin{itemize}
\item \texttt{KrzyzUniformBoundMultiBandExact} and \texttt{KrzyzUniformBoundMultiBandRational} (Theorem~\ref{thm:main});
\item \texttt{KrzyzUniformBoundExact} and \texttt{KrzyzUniformBoundRational} (Theorem~\ref{thm:single}).
\end{itemize}
The module \texttt{KrzyzUniformBound.lean} additionally derives the three-digit and eighth-coefficient corollaries \texttt{krzyz\us uniform\us bound\us lt\us three\us digit} and \texttt{krzyz\us eighth\us coefficient\us bound\us lt}, while \texttt{Questions.lean} also records the open statements \texttt{KrzyzEighthCoefficientConjecture} and \texttt{KrzyzConjecture}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Structure of the Lean~4 formalization \texttt{TruthMines.KrzyzUniformBound} ($11$ files, $9{,}385$ lines).}
\label{tab:modules}
\begin{tabular}{@{}lrl@{}}
\toprule
Module & Lines & Role in the proof \\
\midrule
\texttt{Defs.lean} & $83$ & Atomic configurations, $S_\mu$, $f_\mu$, $\varphi_\mu$, $\varphi_\mu'$, and $\Csb$ \\
\texttt{LogRepresentation.lean} & $134$ & Lemma~\ref{lem:log} \\
\texttt{CaratheodoryToeplitz.lean} & $1{,}804$ & Finite Carath{\'e}odory--Toeplitz theorem; Lemma~\ref{lem:toeplitz} \\
\texttt{AtomicBoundaryIntegral.lean} & $638$ & Lemma~\ref{lem:boundary} and Proposition~\ref{prop:reduction} \\
\texttt{SlopeDistribution.lean} & $1{,}988$ & Lemmas~\ref{lem:shape}, \ref{lem:cotcs}, and~\ref{lem:slope} \\
\texttt{OscillatoryBounds.lean} & $1{,}429$ & $\psi$, $H$, Propositions~\ref{prop:sublevel} and~\ref{prop:superlevel}, Theorem~\ref{thm:single-atomic} \\
\texttt{NumericBound.lean} & $220$ & $\Csb < 86587/100000$ \\
\texttt{CoupledMultiBandOscillation.lean} & $2{,}214$ & Section~\ref{sec:coupled} \\
\texttt{CoupledNumericBound.lean} & $595$ & Schedule~\eqref{eq:cutoffs}, Proposition~\ref{prop:enclosure}, $\Cmb < \Csb$ \\
\texttt{KrzyzUniformBound.lean} & $141$ & Theorems~\ref{thm:main} and~\ref{thm:single} \\
\texttt{Questions.lean} & $139$ & Named statements and open conjectures \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:modules} maps each part of the argument to its Lean module.
The three largest modules carry the analytic core: the coupled multi-band argument of Section~\ref{sec:coupled} ($2{,}214$ lines), the slope geometry and cotangent Cauchy--Schwarz inequality ($1{,}988$ lines), and the Carath{\'e}odory--Toeplitz reduction ($1{,}804$ lines).

\subsection{Independent audit and reproduction}

In the source repository (\nolinkurl{tomato414941/truth-mines}, commit \texttt{e649778}), the following commands reproduce:
\begin{itemize}
\item the build;
\item the kernel axiom audit, which reads the axioms and \texttt{sorry} warnings from Lean's kernel environment and allows only the three standard axioms;
\item a standalone Python audit (standard library only, with every check raising an explicit \texttt{AssertionError}, never an \texttt{assert} statement, so that the checks stay active under \texttt{-O});
\item the $8$-test unit suite of that audit.
\end{itemize}
\begin{verbatim}
lake build TruthMines.KrzyzUniformBound.Questions
python3 tools/verify_lean.py --compiled --allow-no-theorems --json \
  TruthMines/KrzyzUniformBound/*.lean
python3 -O -B experiments/krzyz-uniform-bound/verify_krzyz_bound.py
python3 -O -B -m unittest discover -s experiments/krzyz-uniform-bound -v
\end{verbatim}
The script \texttt{verify\us krzyz\us bound.py} (also included as an ancillary file with this manuscript) performs three checks.
\begin{enumerate}
\item It re-verifies $\Csb < 86587/100000$ in exact rational arithmetic.
\item It independently re-derives the enclosure of Proposition~\ref{prop:enclosure} in exact rational arithmetic, using the same Taylor polynomials and the endpoints $3.141592\,\alpha$ and $3.141593\,\alpha$ directly.
It also checks that the schedule is strictly decreasing, that $s_{10} > 1$, that every $c_k \le 1$, and that the linear coefficient is $27/47$.
\item It runs floating-point stress tests on $30$ atomic configurations: six named cases and $24$ pseudo-random cases.
The named cases include the Krzy{\.z} extremal configurations for $n = 1, 3, 5$ and a single atom of mass $4$, for which the set $\{\varphi' \le 2\}$ is the single point $\theta = \pi$; an auxiliary check evaluates this edge case on a $4{,}096$-subinterval grid (excluding the atom $\theta = 0$) to exercise Lemma~\ref{lem:cotcs} with a null sublevel set.
The main $30$-configuration stress suite checks $|a_n| \le \Csb$ (computed by a Taylor-coefficient recurrence) to tolerance $10^{-12}$, and uses a $16{,}384$-point offset grid with tolerance $5 \times 10^{-3}$ to check:
\begin{itemize}
\item Lemma~\ref{lem:cotcs} at $\lambda = mn$ for $m \in \{1/2, 1, 2, 100/9\}$;
\item the inequality $I(100/9) \ge \frac{10}{3} I(1)$;
\item lower bounds for the sublevel and superlevel losses.
\end{itemize}
\end{enumerate}
The unit tests confirm the following behavior:
\begin{itemize}
\item both rational certificates pass at the stated targets and fail at the smaller targets $86586/100000$ and $85083/100000$;
\item in the single-point case, the computed slope at $\theta = \pi$ equals $2$ exactly;
\item the check helper raises under \texttt{-O};
\item the command-line entry point succeeds under \texttt{-O -B};
\item the slope evaluator rejects configurations with colliding atoms.
\end{itemize}
The Python audit is a cross-check and is not part of the trusted base.

\subsection{AI assistance disclosure}

In accordance with Hexagon's transparency norms, we record how AI systems contributed to this work.
The human contributor directed the research program, approved the publication scope, and takes responsibility for the submission.
AI coding and reasoning agents formulated the proof strategy, including the coupled inner-crossing estimate, the multi-band decomposition, and the band schedule.
They also wrote the Lean~4 proof modules and the standalone Python verifier, performed automated statement-fidelity and axiom audits, and drafted this manuscript.
No independent human peer review has been performed yet.
Every mathematical claim in Theorems~\ref{thm:main}, \ref{thm:single}, \ref{thm:single-atomic}, and~\ref{thm:coupled} is checked directly by the Lean~4 kernel without unverified external oracles, and every numbered lemma, proposition, and corollary of Sections~\ref{sec:reduction}--\ref{sec:schedule} corresponds to the Lean declaration or proof step cited beneath it.
Remarks~\ref{rem:K0} and~\ref{rem:diminishing}, the narrative prose, and all floating-point values quoted for orientation are not part of the formal development.

\bibliographystyle{plain}
\bibliography{references}

\end{document}